\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,longtable}
\usepackage[margin=24mm,top=25mm,bottom=25mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue]{hyperref}
\usepackage{microtype}
\usepackage{indentfirst}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}\z@
  {.5\linespacing\@plus.7\linespacing}{.15\linespacing}
  {\normalfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}\z@
  {.5\linespacing\@plus.7\linespacing}{.15\linespacing}
  {\normalfont\itshape}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Adef}{\mathcal A}
\newcommand{\Bdef}{\mathcal B}
\newcommand{\ddim}{\underline{\dim}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\Qfam}{\mathsf Q}
\newcommand{\bx}{\bar x}
\newcommand{\by}{\bar y}
\numberwithin{equation}{section}
\allowdisplaybreaks
\title[A counterexample to Ringel's Problem 6]{A counterexample to Ringel's Problem 6\\
  on one-domestic algebras}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 13, 2026}
\hypersetup{pdftitle={A counterexample to Ringel's Problem 6 on one-domestic algebras},pdfauthor={Qiyue Tang}}
\begin{document}
\begin{abstract}
We give a negative answer to Ringel's Problem~6 on one-domestic
algebras, posed in his ICRA~9 lectures in 2000 and published in 2002.
Over every algebraically closed field, we construct a ten-dimensional
one-domestic algebra whose Auslander--Reiten quiver has infinitely many
components that are not homogeneous tubes.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

\subsection{Background and the question}

Domestic representation type relates two kinds of finiteness: the number
of scalar families needed to describe modules and the arrangement of
indecomposable modules in Auslander--Reiten components. Almost-split
sequences, introduced by Auslander and Reiten \cite{AR}, encode the
irreducible maps adjacent to each indecomposable module. For tame
algebras, Crawley-Boevey proved that, in each fixed dimension, all but
finitely many indecomposable modules are isomorphic to their
Auslander--Reiten translates \cite{CB88}. The number of exceptional
components over all dimensions is a separate question.

String algebras provide a concrete setting for this question.
Butler and Ringel described their indecomposable modules and
almost-split sequences by strings and bands \cite{BR}. In his 2000
survey, Ringel explained that a one-domestic string algebra has only
finitely many doubly infinite string configurations, whereas two-domestic
string algebras can have infinitely many such configurations
\cite[p.~58]{Ringel00}. The distinction concerns the whole
Auslander--Reiten quiver and persists even though only finitely many
exceptions occur in each fixed dimension.

In an account of his lectures at ICRA~9 in Beijing in 2000, published in 2002,
Ringel asked the following question \cite[Problem~6, p.~8 of the
author's manuscript]{Ringel}:
\begin{quote}
If an algebra is one-domestic, are all but finitely many components
of its Auslander--Reiten quiver homogeneous tubes?
\end{quote}
Ringel already described two-domestic examples with infinitely many
components of type $\mathbb Z A_\infty^\infty$ in the same discussion.
The one-domestic question is also recorded as Problem~14.37 in
Schr\"oer's \emph{Atlas of Finite-Dimensional Algebras}
\cite{Atlas}.

The subsequent theory of domestic algebras includes constructions with
many nonperiodic components. Bobi\'nski, Dr\"axler and Skowro\'nski
studied such algebras in \cite{BDS}. Bobi\'nski and Skowro\'nski
developed iterated one-point extensions by two-ray modules in
\cite{BS}; Bobi\'nski later gave complete normal forms for admissible
algebras with formal two-ray modules \cite{Bob}. These normal forms
will supply a finite-dimensional classification used below.
The generic-module theorem of Crawley-Boevey \cite{CB} gives another
description of domesticity: it relates the numbers of scalar families
in finite dimensions to the numbers of generic modules of each
endolength. We compute both quantities for the example.

\subsection{The algebra and the result}

Let $k$ be an algebraically closed field. Let $Q$ have vertices $E,F$
and arrows
\[
 u:F\longrightarrow E,\qquad v:E\longrightarrow F,
 \qquad w:E\longrightarrow E.
\]
Paths are composed from right to left. Set
\begin{equation}\label{eq:algebra}
 A=kQ/(w^2,\,uvu,\,vuv-vw).
\end{equation}

\begin{theorem}\label{thm:main}
The algebra $A$ has dimension ten and is one-domestic. It has exactly
one generic module up to isomorphism, of endolength three. Its
Auslander--Reiten quiver has infinitely many components that are not
homogeneous tubes.
\end{theorem}

Thus Theorem~\ref{thm:main} gives a negative answer to Ringel's
Problem~6 over every algebraically closed field.
The quiver and relation pattern have a precedent in Han's
classification of two-point algebras \cite[p.~66, case~(2.2.2.2)]{Han}:
the relation $\mu\alpha-\mu\nu\mu$ becomes $vw-vuv$ under
$\alpha=w$, $\mu=v$, $\nu=u$, and our algebra satisfies
$\alpha^2=\nu\mu\nu=0$. The result here is the combination of
one-domesticity with infinitely many nonhomogeneous components for
this particular algebra.

\subsection{Proof and conventions}

We first identify the corner $e_EAe_E$ with the four-dimensional
string algebra
\[
 R=k\langle x,y\rangle/(x^2,y^2,xy).
\]
An $A$-module is then described by an $R$-module and two subspaces
in explicitly defined defect spaces. String and band bases, followed
by explicit changes of those subspaces, place every finite-dimensional
$A$-module in a fixed five-vertex graded window. This gives a dense
restriction from a specified algebra in Bobi\'nski's classification.
Its two scalar families restrict to the same family of $A$-modules.
For every positive integer $d$, we obtain
\[
 \mu_A(d)=\begin{cases}1,&3\mid d,\\0,&3\nmid d,\end{cases}
\]
and display the unique generic module.

We next construct modules $N_p$, $p\geq1$, and compute their
minimal projective presentations, all positive Auslander--Reiten
translates, and almost-split sequences. Their middle terms have local
endomorphism rings with cube-zero radicals. The $N_p$ lie in distinct
maximal translation orbits and satisfy
$\dim_k\tau^nN_p=3n+O_p(1)$. An elementary graph lemma shows that
infinitely many full components contain these orbits. Its proof
averages module dimensions along translation orbits and bounds the
number of leaves of the resulting orbit graphs.

All modules are left modules. We write $\Lambda\text{-mod}$ for
the category of finite-dimensional modules over a finite-dimensional
$k$-algebra $\Lambda$, and $D_k=\Hom_k(-,k)$ for vector-space duality.
The functor on projectives $\nu=D_k\Hom_\Lambda(-,\Lambda)$ is
the Nakayama functor. The symbols $\rad$ and $\operatorname{top}$
denote the Jacobson radical and the quotient of a module by its radical.
For an $A$-module $M$ we put
$\dim_E M=\dim_k e_EM$, $\dim_F M=\dim_k e_FM$, and
$\ddim M=(\dim_E M,\dim_F M)$.
The simple module supported at $F$ is denoted by $S_F$.
We put $P_E=Ae_E$, $P_F=Ae_F$, and $I_i=D_k(e_iA)$ for $i=E,F$.
The arrow actions of $u,v,w$ are denoted by $U,V,W$.
When $V$ denotes a vector space, the action of $v$ is denoted by $V_A$.
The $R$-core of an $A$-module $M$ means $e_EM$, with
$x=UV$ and $y=W$.
The matrix $J_m(\lambda)$ is the $m\times m$ Jordan block with
eigenvalue $\lambda$ and superdiagonal entries one.
An empty indexed list is omitted, and an empty sum is zero.

The number $\mu_\Lambda(d)$ is the least number of
$\Lambda$--$k[t]$-bimodules, free of rank $d$ on the right, whose
specializations at $t=\lambda\in k$ contain all but finitely many
isomorphism classes of indecomposable $d$-dimensional modules.
An algebra is tame if these numbers are finite. It is $t$-domestic
if $t$ is the least number of fixed $\Lambda$--$k[t]$-bimodules,
free of finite rank on the right, whose tensor products with
finite-dimensional indecomposable $k[t]$-modules contain all but
finitely many indecomposable $\Lambda$-modules in each dimension
\cite[p.~38]{Ringel00}. In particular, one-domestic means that one
such bimodule suffices and none can be omitted.
A generic module is an
indecomposable infinite-dimensional module of finite length over its
full endomorphism ring, and this length is its endolength.

The Auslander--Reiten quiver has indecomposable finite-dimensional
modules as vertices and irreducible maps as arrows, with the usual
multiplicities. For a nonprojective indecomposable $M$, the translation
$\tau M$ is the first term of the almost-split sequence ending at
$M$. A maximal $\tau$-orbit is an equivalence class for the relation
generated by $M\sim\tau M$ whenever the latter is defined.
The mesh rule pairs an arrow $X\to Y$ with an arrow $\tau Y\to X$
when $Y$ is nonprojective; it follows from the middle term of the
almost-split sequence ending at $Y$.
A full component means a connected component of this quiver,
including its projective and injective vertices. A homogeneous tube
is a stable component of type $\mathbb Z A_\infty/\langle\tau\rangle$;
every module in it is isomorphic to its translate.

\section{The algebra and its local corner}\label{sec:algebra}

Put $x=uv$, $y=w$, $h=wu$, $q=vw$, and $z=wuv$. The relations imply
$x^2=xw=vwu=0$. Every path reduces to one of the idempotents, the three arrows,
the length-two paths $uv,vu,wu,vw$, or $wuv$: $w^2$ and $uvu$
vanish, $vuv$ reduces to $vw$, and every extension of $wuv$
vanishes. Thus
\begin{equation}\label{eq:basis}
 e_E,e_F,u,v,w,x,vu,h,q,z
\end{equation}
span $A$. For independence one can realize $A$ explicitly. Let
\[
 R=k\langle x,y\rangle/(x^2,y^2,xy),\qquad
 M=R/(x-y)R
\]
as right $R$-modules. The basis of $R$ is $1,x,y,yx$, and
$(x-y)R=\Span_k(x-y,yx)$. On $R\oplus M$, use the two projections as
idempotents, let $u:M\to R$ send $\overline1$ to $x$, let
$v:R\to M$ be the quotient map, and let $w:R\to R$ be left
multiplication by $y$. These maps satisfy \eqref{eq:algebra}.

The right module $M$ has basis $\overline1,\overline x$, with
$\overline1x=\overline1y=\overline x$ and
$\overline xx=\overline xy=0$. A map $M\to R$ is determined by
the image $r$ of $\overline1$, subject to $r(x-y)=0$.
For $r=a+bx+cy+dyx$, this equation is
$a(x-y)+c(yx)=0$, so $r\in\Span_k(x,yx)$.
A map $R\to M$ has arbitrary image of $1$, and an endomorphism
of $M$ has arbitrary image of $\overline1$. Hence the four blocks
of $\End_R(R\oplus M)$ have dimensions $4,2,2,2$:
$\Hom_R(M,R)=\Span_k(u,wu)$,
$\Hom_R(R,M)=\Span_k(v,vw)$, and
$\End_R(M)=\Span_k(1,vu)$. On $R$, the maps $1,w,uv,wuv$
are independent. Thus the ten elements in \eqref{eq:basis} are
independent, and
\begin{equation}\label{eq:end-realization}
 A\simeq\End_R(R\oplus M),\qquad e_EAe_E\simeq R.
\end{equation}

\section{Every finite module lifts to one window}\label{sec:density}

We give $A$ the grading
\[
 \deg u=0,\qquad\deg v=\deg w=1.
\]
Consequently $\deg x=\deg y=1$ on $R$.

\begin{proposition}\label{prop:grading}
Every finite-dimensional $A$-module has a grading whose $E$-space is
supported in degrees $-1,0,1$ and whose $F$-space is supported in
degrees $0,1$.
\end{proposition}

\subsection{Factorizations and their two flags}

Write an $A$-module as $(X,H;U,V,y)$, with $X$ at $E$ and $H$ at $F$.
The $R$-action on $X$ has $x=UV$. For an $R$-module $X$, set
\[
 K(X)=\ker x,\qquad D(X)=X/(x-y)X,
 \qquad\theta_X:D(X)\longrightarrow K(X),\quad[z]\longmapsto xz.
\]
Since $x(x-y)=0$, this map is well defined. The remaining relations of
$A$ say exactly that the module is a factorization
\begin{equation}\label{eq:factor}
 D(X)\xrightarrow{\alpha}H\xrightarrow{\beta}K(X),
 \qquad\beta\alpha=\theta_X.
\end{equation}
Here $U$ is $\beta$ followed by inclusion, and $V$ is the quotient map
to $D(X)$ followed by $\alpha$.

The defect spaces are
\[
 \Adef(X)=\ker\theta_X=\ker x/(x-y)X,
 \qquad\Bdef(X)=\operatorname{coker}\theta_X=\ker x/xX.
\]
Modulo direct summands isomorphic to the simple $S_F$, a factorization
over a fixed $X$ is classified by the two subspaces
\begin{equation}\label{eq:flags}
 L=\ker\alpha\subseteq\Adef(X),\qquad
 J=\im\beta/xX\subseteq\Bdef(X),
\end{equation}
under the simultaneous action of $\operatorname{Aut}_R(X)$.
Indeed, split a complement of $\ker\beta\cap\im\alpha$ in
$\ker\beta$; this is an $S_F$-summand. For the remaining factorization,
$H/\im\alpha\to\im\beta/\im\theta_X$ is an isomorphism. Choosing a
complement of $\im\alpha$ and a section $s:J\to K(X)$ gives
\begin{equation}\label{eq:normal-factor}
 H=(D(X)/L)\oplus J,\quad
 \alpha(d)=(d+L,0),\quad
 \beta(d+L,j)=\theta_X(d)+s(j).
\end{equation}
Two sections differ by a map $J\to\im\theta_X$. Since
$D(X)/L\to\im\theta_X$ is onto, this difference lifts to a map
$J\to D(X)/L$. The corresponding upper triangular change of basis
on $(D(X)/L)\oplus J$ identifies the two factorizations. Thus the
pair $(L,J)$ determines the factorization up to isomorphism.

\subsection{Gradings of the indecomposable \texorpdfstring{$R$}{R}-modules}

The algebra $R$ is a string algebra. A string is a word in arrows
and formal inverse arrows, with no immediate cancellation and with no
subword, or inverse subword, given by a zero relation. Its module has
one basis vector at each word vertex, with arrow maps along the
corresponding oriented edges. A band is a cyclic word whose positive
powers are strings and which is not itself a proper power. Its module
is obtained by replacing the word vertices by equal-dimensional
spaces and placing an invertible Jordan block on one edge. We use
the complete string-and-band classification \cite[\S3, p.~161]{BR}. In traversal
notation write $\bx,\by$ for the inverse letters of $x,y$. The forbidden
pairs are
\[
 xx,yy,yx,\bx\bx,\by\by,\bx\by
\]
and cancellation pairs. The transition graph consists of the cycles
$x\leftrightarrow\by$ and $\bx\leftrightarrow y$, with bridges
$x\to y$ and $\by\to\bx$. Hence a string crosses at most one bridge.
After inversion, a bridged string may be assumed to cross $\by\bx$.

On a string, each interior vertex is incident with exactly one $x$-edge.
The $x$-edges form a matching. Therefore a basis of $\Bdef$ consists of
the endpoints not incident with an $x$-edge, with the empty string
contributing one vector. The following gradings cover all pure strings
up to inversion. Each letter $x,y$ raises degree by one; each $\bx,\by$
lowers it.
\begin{center}\small
\begin{tabular}{llll}
\toprule
String & Initial degree & $\Adef$ degrees & $\Bdef$ degrees\\
\midrule
Empty string & $0$ & $0$ & $0$\\
$(x\by)^p$, $p\geq1$ & $0$ & $0$ & $0$\\
$(\bx y)^p$, $p\geq1$ & $0$ & $0$ & $0$\\
$\bx(y\bx)^p$, $p\geq0$ & $1$ & none & none\\
$\by(x\by)^p$, $p\geq0$ & $1$ & $0$ & $0,1$\\
\bottomrule
\end{tabular}
\end{center}
Each listed degree represents a one-dimensional space. For $(x\by)^p$, take $a_0,\ldots,a_p$ in degree zero and
$b_1,\ldots,b_p$ in degree one, with
\[
 xa_i=b_{i+1}\quad(0\leq i<p),\qquad
 ya_i=b_i\quad(1\leq i\leq p).
\]
The other arrow images vanish. The image of $x-y$ is the whole
span of the $b_i$: its columns are $b_1,b_2-b_1,\ldots,b_p-b_{p-1},-b_p$.
Since $\ker x=\Span(b_1,\ldots,b_p)\oplus ka_p$ and
$xX=\Span(b_1,\ldots,b_p)$, both defects are represented by
$a_p$ in degree zero.

For $(\bx y)^p$, take $a_1,\ldots,a_p$ in degree minus one and
$b_0,\ldots,b_p$ in degree zero, with $xa_i=b_{i-1}$ and $ya_i=b_i$.
The kernel of $x$ is the span of all $b_i$, the image of $x$
is the span of $b_0,\ldots,b_{p-1}$, and the image of $x-y$
is spanned by the independent differences $b_{i-1}-b_i$.
Both defects therefore have dimension one in degree zero.

For $\bx(y\bx)^p$, take $a_0,\ldots,a_p$ in degree zero and
$b_0,\ldots,b_p$ in degree one, with $xa_i=b_i$ and
$ya_i=b_{i+1}$ for $i<p$, and $ya_p=0$.
The map $x$ between these two layers is the identity, and $x-y$
has a triangular matrix with diagonal entries one. Thus both defects
vanish.

For $\by(x\by)^p$, take $c_0,\ldots,c_p$ in degree zero and
$d_0,\ldots,d_p$ in degree one, with $yc_i=d_i$ and
$xc_i=d_{i+1}$, where $d_{p+1}=0$. The matrix of $x-y$
has diagonal entries minus one, so its image is the whole upper layer.
Its $x$-kernel is the upper layer plus $kc_p$, while its $x$-image
is $\Span(d_1,\ldots,d_p)$. Thus $\Adef= k[c_p]$ in degree zero,
and $\Bdef=k[c_p]\oplus k[d_0]$ in degrees zero and one.
The empty string is the one-dimensional zero-action module, giving
the first row of the table. All these computations include their
smallest allowed indices.

Every bridged string, up to inversion, has the form
\[
 L_a(p)R_b(q),\qquad p,q\geq0,\quad a,b\in\{0,1\},
\]
where
\[
 L_0(p)=\by(x\by)^p,\quad L_1(p)=(x\by)^{p+1},\quad
 R_0(q)=(\bx y)^q\bx,\quad R_1(q)=(\bx y)^{q+1}.
\]
Place the bridge vertex in degree zero. The left part has degrees
$0,1$ and the right part degrees $-1,0$. The defects are
\begin{center}
\begin{tabular}{ccccc}
\toprule
$a$ & $b$ & $\dim\Adef_0$ & $\dim\Bdef_0$ & $\dim\Bdef_1$\\
\midrule
0&0&0&0&1\\
0&1&1&1&1\\
1&0&0&0&0\\
1&1&1&1&0\\
\bottomrule
\end{tabular}
\end{center}
Here is an explicit calculation of the table.  Write the left part
of $L_0(p)R_b(q)$ as
\[
 c_0,\ldots,c_p\in X_0,\qquad d_0,\ldots,d_p\in X_1,
 \qquad yc_i=d_i,\quad xc_i=d_{i+1},\quad d_{p+1}=0.
\]
The bridge vertex is $c_p$.  For $L_1(p)R_b(q)$ there is one
additional vector $c_{-1}\in X_0$, with
$xc_{-1}=d_0$ and $yc_{-1}=0$.  These formulas describe precisely
the words $\by(x\by)^p$ and $(x\by)^{p+1}$, respectively.  On the
span of $c_0,\ldots,c_p$, the map $x-y$ has the columns
\[
 d_1-d_0,\ d_2-d_1,\ldots,d_p-d_{p-1},\ -d_p.
\]
In the ordered basis $d_0,\ldots,d_p$ this is a triangular
matrix of determinant $(-1)^{p+1}$.  Thus $(x-y)X_0=X_1$
in both cases.

Identify $b_0=c_p$.  For the right part $R_0(q)$ take vectors
\[
 t_1,\ldots,t_{q+1}\in X_{-1},\qquad
 b_0,\ldots,b_q\in X_0,
\]
where $xt_i=b_{i-1}$, $yt_i=b_i$ for $1\leq i\leq q$,
and $xt_{q+1}=b_q$, $yt_{q+1}=0$.  The columns of $x-y$
on these vectors are
\[
 b_0-b_1,\ldots,b_{q-1}-b_q,b_q.
\]
Their matrix in $b_0,\ldots,b_q$ is triangular with determinant
$1$.  For $R_1(q)$ there is instead one additional vector
$b_{q+1}\in X_0$, and $yt_{q+1}=b_{q+1}$; the columns become
\[
 b_0-b_1,\ldots,b_q-b_{q+1}.
\]
They are linearly independent and have a one-dimensional cokernel.
All arrow images not specified by the left and right parts are zero.

The map $x$ is injective on $X_{-1}$, and its kernel in degree
zero is exactly the span of the indicated $b_i$.  It follows from
the right-hand matrices that
\[
 \dim\Adef(X)_0=b,\qquad \dim\Bdef(X)_0=b.
\]
In degree one, $xX_0$ is the span of $d_1,\ldots,d_p$ for
$a=0$, and of $d_0,\ldots,d_p$ for $a=1$.  Consequently
\[
 \Adef(X)_1=0,\qquad \dim\Bdef(X)_1=1-a.
\]
There are no defects in degree $-1$.  Moreover, the surjectivity
of $x-y:X_0\to X_1$ gives $D(X)_1=0$.  When $p=0$, the
left matrix is $(-1)$; when $q=0$, the right matrices are $(1)$
and $\binom{1}{-1}$, respectively.  Thus the same calculation
includes all zero indices and is valid in every characteristic.

There is one primitive band. Its modules have two equal-dimensional
layers, with $x=I$ and $y=J_n(\lambda)$ from the lower to the upper
layer, $\lambda\ne0$. If $\lambda\ne1$, both defects vanish and
the layers can be placed in degrees $0,1$. If $\lambda=1$,
$\Bdef=0$ and $\Adef$ is one dimensional; place the layers in
degrees $-1,0$. The parameter $0$ is already an $x$-ended string,
and the reciprocal infinity case is a $y$-ended string. Thus for
every finite $R$-module the direct sum of these gradings gives
\begin{equation}\label{eq:grades}
 X=X_{-1}\oplus X_0\oplus X_1,\quad
 \Adef(X)=\Adef(X)_0,\quad
 \Bdef(X)=\Bdef(X)_0\oplus\Bdef(X)_1,
\end{equation}
and $D(X)$ is supported in degrees $-1,0$.

\subsection{All endpoint shears are realized}

We claim that every map $T:\Bdef(X)_0\to\Bdef(X)_1$ is induced
by an $R$-endomorphism $f$ of degree one. It is enough to realize
one matrix entry between indecomposable summands.

A source with a degree-zero $\Bdef$ endpoint has a lower section
\[
 a_1,\ldots,a_m\text{ in degree }-1,
 \qquad b_0,\ldots,b_m\text{ in degree }0,
 \qquad xa_i=b_{i-1},\ ya_i=b_i,
\]
with distinguished endpoint $b_m$. For a pure $(\bx y)^m$ string this
is the whole module; for a bridged string ending in $y$ it is the
right-hand part. For the other source types one takes $m=0$ and
$b_0$ to be the final endpoint.

A target with a degree-one $\Bdef$ endpoint has an upper section
\[
 c_0,\ldots,c_{\ell-1}\text{ in degree }0,
 \quad d_0,\ldots,d_{\ell-1}\text{ in degree }1,
 \quad yc_j=d_j,\ xc_j=d_{j+1},\ d_\ell=0.
\]
Here $d_0$ is the distinguished endpoint. With out-of-range vectors
equal to zero, put
\begin{equation}\label{eq:shear}
 f(a_i)=c_{m-i},\qquad f(b_i)=d_{m-i},
\end{equation}
and send every other source vector to zero. The commutation equations
are
\[
 f(xa_i)=d_{m-i+1}=xf(a_i),\qquad
 f(ya_i)=d_{m-i}=yf(a_i).
\]
In these equations $m-i\geq0$, so truncation introduces no negative
endpoint error. The extra arrows at a bridge go from degree zero to
degree one; both sides of their commutation equations vanish. The
case $m=0$ has no omitted incoming source arrow at its selected
endpoint. Thus $f$ is an $R$-map realizing the required entry.

Summing these maps realizes an arbitrary $T$. Since $f$ has degree
one, it satisfies $f^3=0$ and induces zero on $\Adef$. Therefore
$1+f$ is an automorphism fixing $\Adef$ pointwise and inducing
$1+T$ on $\Bdef$.

\subsection{Homogeneous flags and the window algebra}

The flag $L$ in \eqref{eq:flags} is already homogeneous. Given
$J\subseteq\Bdef_0\oplus\Bdef_1$, let $P$ be its projection to
$\Bdef_0$ and let $K=J\cap\Bdef_1$. Modulo $K$, the subspace
$J$ is the graph of a map $P\to\Bdef_1/K$. Extend the negative
of a lift to a map $T:\Bdef_0\to\Bdef_1$. Then
$(1+T)J=P\oplus K$. The preceding shear realizes this change while
fixing $L$.

Use \eqref{eq:normal-factor} with a graded section $s$, shifting
the grading on $D/L$ up by one and leaving the grading on $J$
unchanged. The $F$-space is then supported in degrees $0,1$,
$U$ has degree zero, and $V,y$ have degree one. Additional $S_F$
summands may be put in degree zero. This proves
Proposition~\ref{prop:grading}.

The corresponding window has vertices
\[
 3=E_{-1},\quad \zeta=F_0,\quad 2=E_0,\quad 1=F_1,\quad0=E_1,
\]
where $\zeta$ is a vertex, distinct from the path $z=wuv$.
Its arrows are
\[
 a_1:1\to0,\quad a_2:2\to1,\quad a_3:3\to2,
 \quad b:2\to0,\quad g:\zeta\to2,\quad c:3\to\zeta,
\]
and its algebra is
\begin{equation}\label{eq:B}
 B=kQ_B/(a_1a_2g,\,ba_3,\,a_2gc-a_2a_3).
\end{equation}
The restriction functor is induced by
\begin{equation}\label{eq:fold}
 e_E=e_0+e_2+e_3,\quad e_F=e_1+e_\zeta,
 \quad u=a_1+g,\ v=a_2+c,\ w=b+a_3.
\end{equation}
Proposition~\ref{prop:grading} proves that $\Res:B\text{-mod}\to
A\text{-mod}$ is dense. It preserves total dimension and nonzero
objects. An indecomposable $A$-module therefore has an indecomposable
$B$-lift: any nontrivial decomposition of the lift would restrict to
one of the original module. Applying density to the regular
$A$-module also proves that the algebra homomorphism \eqref{eq:fold}
is injective: its kernel annihilates every restriction and hence
annihilates $A$.

\section{The complete parameter and generic count}\label{sec:generic}

The algebra \eqref{eq:B} is exactly Bobi\'nski's defining-system
algebra for
\[
 p=(2),\qquad q=(1),\qquad S_1=T_1=\{2\}.
\]
The conditions in \cite[\S1.3]{Bob} are satisfied: the two sequences
have the same length, $\sum_i p_i=2$, and
$T_1=S_1=\{2\}\subseteq[2,3]$, with no consecutive elements and
$3\notin T_1$. In the notation of \cite[\S1.4]{Bob}, the vertices
$x_{1,j}$, $0\leq j\leq3$, are our vertices $j$, and $z_{1,2}$
is $\zeta$. The arrows $\alpha_{1,j},\beta_{1,1},\gamma_{1,2},\xi_{1,1}$
are $a_j,b,g,c$, respectively. Substitution gives exactly the three
relations in \eqref{eq:B}. Its band
set in \cite[\S1.8]{Bob} consists of the outer word and the inner
word, each of length three.\footnote{In the arXiv v2 display defining
$B_x$ in \S1.6, the final $\alpha$ index omits $p_i$.
The composable cycle is $a_3c^{-1}g^{-1}$ in our quiver. This is
confirmed internally by \S3.9, which defines the newly added cycle as
$B=\omega\alpha\xi\gamma$ with
$\alpha=\alpha_{i,p_i+|T_i|+1}$. These indices give the composable cycle displayed here.} The complete classification theorem
\cite[\S1.15]{Bob}, with its matrices in \S1.9, gives the following
two parameter families for every $m\geq1$:
\begin{center}\small
\begin{tabular}{lll}
\toprule
Family & Nonzero spaces & Nonzero arrow matrices\\
\midrule
$O_\lambda(m)$ & $0,1,2$, each $k^m$
  & $a_1=a_2=I$, $b=J_m(\lambda)$\\
$I_\mu(m)$ & $2,\zeta,3$, each $k^m$
  & $a_3=c=I$, $g=J_m(\mu)$\\
\bottomrule
\end{tabular}
\end{center}
Here $\lambda,\mu\in k^*$. Both families are indexed by all nonzero scalars, including $\mu=1$. The other five types are discretely indexed. To see that only
finitely many occur in each dimension, let $\ell(C)$ be the number of
letters in a string word $C$. The dimensions of the normal forms in
\cite[\S\S1.10--1.14]{Bob}, specialized to our two bands, are
\begin{center}\small
\begin{tabular}{ll}
\toprule
Normal form & Total dimension\\
\midrule
$Q(B_{\mathrm{in}},m)$ & $3m+1$\\
$M(C)$ & $\ell(C)+1$\\
$N(C)$, $C$ nonempty & $\ell(C)+3$\\
$L(C)$ & $\ell(C)+2$\\
$N(C,C')$ & $\ell(C)+\ell(C')+4$\\
\bottomrule
\end{tabular}
\end{center}
Here $B_{\mathrm{in}}=a_3c^{-1}g^{-1}$ is the inner band,
and the symbols in the first column are the normal forms of that
classification. The empty-word conventions give zero modules, simple modules, or
modules already among the listed string forms.
Each dimension formula counts one basis vector for each word vertex,
together with the one or two added endpoint vectors in the defining
normal form. Since the alphabet is finite, a bound on total dimension
bounds all word lengths and the integer $m$. This proves the required
finiteness of the discrete list.

For a vector space $V$ and an endomorphism $T$ define
\begin{equation}\label{eq:Q}
 \Qfam(T)_E=V\oplus V,\quad\Qfam(T)_F=V,\qquad
 U=\binom I0,\quad V_A=(0\ I),\quad
 W=\begin{pmatrix}0&T\\0&0\end{pmatrix}.
\end{equation}
Set $\Qfam_\lambda(m)=\Qfam(J_m(\lambda))$. Restriction of
$O_\lambda(m)$ is exactly $\Qfam_\lambda(m)$. The restriction
of $I_\mu(m)$ has $U=(J_m(\mu),0)^t$, $V_A=(0,I)$, and
$W=\bigl(\begin{smallmatrix}0&I\\0&0\end{smallmatrix}\bigr)$.
The change of basis $\operatorname{diag}(J_m(\mu)^{-1},I)$ at $E$
turns it into $\Qfam(J_m(\mu)^{-1})$. This is isomorphic to
$\Qfam_{\mu^{-1}}(m)$: if $N=J_m(\mu)-\mu I$, then
$J_m(\mu)^{-1}-\mu^{-1}I$ is $N$ times an invertible polynomial
in $N$ and has nilpotency index $m$. This argument works in every
characteristic.

For arbitrary vector spaces, every ordinary homomorphism
$\Qfam(T)\to\Qfam(T')$ is precisely
\begin{equation}\label{eq:Qhom}
 h_E=\begin{pmatrix}S&H\\0&S\end{pmatrix},\qquad h_F=S,
 \qquad ST=T'S,
\end{equation}
where $H$ is an arbitrary $k$-linear map. Composition is
\[
 (S',H')(S,H)=(S'S,S'H+H'S).
\]
For $T=J_m(\lambda)$, put $N=T-\lambda I$. The vector at the
end of its Jordan chain is cyclic, so an operator commuting with $N$
is uniquely determined by its value on that vector and is a polynomial
in $N$. Its centralizer is consequently $k[N]\simeq k[s]/(s^m)$,
a local ring. The $H$-terms in \eqref{eq:Qhom} form a square-zero
ideal, with this centralizer as quotient. Thus
$\End_A(\Qfam_\lambda(m))$ is local and $\Qfam_\lambda(m)$
is indecomposable. An isomorphism in \eqref{eq:Qhom} has invertible
$S$ and hence gives a similarity of the two Jordan blocks, which
determines both $\lambda$ and $m$.

Density and the complete $B$-classification prove
\begin{equation}\label{eq:mu}
 \mu_A(d)=\begin{cases}1,&3\mid d,\\0,&3\nmid d.\end{cases}
\end{equation}
For the upper bound, use \eqref{eq:Q} with $J_m(t)$ over $k[t]$;
for the lower bound, use the infinite pairwise nonisomorphic family
$\Qfam_\lambda(m)$. Equivalently, the single rank-three bimodule with
$T=t$ produces every block by tensoring with $k[t]/(t-\lambda)^m$.

Write $g_A(d)$ for the number of ordinary generic modules of
endolength $d$. Crawley-Boevey's theorem gives
\begin{equation}\label{eq:CB}
 \mu_A(n)=\sum_{d\mid n}g_A(d)
\end{equation}
\cite[Corollary~5.7]{CB}; the exact formula and conventions are also
reproduced in \cite[Theorem~4]{Peacock}. Applying \eqref{eq:CB}
to \eqref{eq:mu} gives $g_A(3)=1$ and $g_A(d)=0$ for $d\ne3$.
Indeed, after $g_A(3)=1$ is known, any additional generic of
endolength $d$ would force $\mu_A(\operatorname{lcm}(3,d))\geq2$.

The unique generic can also be displayed. Put $K=k(t)$ and
$G=\Qfam(m_t)$, where $m_t$ denotes multiplication by $t$ on $K$.
An operator commuting with $m_t$ commutes with every polynomial
in $m_t$ and the inverse of every nonzero such polynomial. It is
therefore $K$-linear and is multiplication by its value at $1$.
Thus the centralizer of $m_t$ is $K$, and \eqref{eq:Qhom} gives
\[
 \End_A(G)=\{(a,H):a\in K,\ H\in\End_k(K)\},
 \qquad(a',H')(a,H)=(a'a,m_{a'}H+H'm_a).
\]
Its square-zero ideal of $H$-terms has quotient $K$, so the ring
is local and $G$ is indecomposable. The first $E$-coordinate,
then its sum with the $F$-coordinate, give an
$\End_A(G)$-composition series with three factors, each the
simple natural $K$-module. Thus $G$ has endolength exactly three
and infinite $k$-dimension.

\section{Auslander--Reiten calculations}\label{sec:AR}

\subsection{Three explicit module families}

For $p\geq0$, define $N_p$ with bases
\[
 (N_p)_E=(e_0,\ldots,e_p,s_0,\ldots,s_{p-1},o),\qquad
 (N_p)_F=(z_0,\ldots,z_{p-1},z_*,f)
\]
and nonzero arrow actions
\begin{equation}\label{eq:N}
 Uz_i=e_{i+1},\quad Uz_*=e_0,\quad
 Ve_i=f\ (0\leq i\leq p),\quad Vs_i=z_i,\quad
 Ws_i=e_i,\quad We_p=o.
\end{equation}
Unlisted images are zero. These matrices satisfy the relations, and
$N_0=P_F=Ae_F$. For $p\geq1$ the $R$-core of $N_p$ is the
indecomposable string $(\by x)^p y$, and $\ker U=kf\subseteq\im V$.
If $N_p$ decomposed, all but one summand would have zero $E$-space,
hence would be sums of $S_F$; the displayed containment rules this
out. Thus $N_p$ is indecomposable, with
\[
 \ddim N_p=(2p+2,p+2).
\]

For $a,b\geq0$, put $r=a+b$ and take the $R$-string
$(\by x)^a(y\bx)^b$ with basis
\[
 S_0,\ldots,S_a;\quad T_0,\ldots,T_{a-1};\quad
 R_1,\ldots,R_b;\quad Q_0,\ldots,Q_{b-1}.
\]
Its nonzero $x,y$ actions are
\begin{align*}
 xT_i&=S_{i+1},&yT_i&=S_i,\\
 xR_j&=Q_{j-1},&yR_j&=Q_j\quad(j<b),
 &yS_a&=Q_0\quad(b>0).
\end{align*}
Both defect spaces are one dimensional, represented by $S_0$.
Define $C^-_{a,b}$ by adding the $F$-basis
\[
 L_0,\ldots,L_{a-1},H_1,\ldots,H_b
\]
and actions
\[
 UL_i=S_{i+1},\quad VT_i=L_i,\quad
 UH_j=Q_{j-1},\quad VR_j=H_j,\quad W=y.
\]
For $C^+_{a,b}$ add two $F$-vectors $d,c$ and set
\[
 VS_i=d\quad(0\leq i\leq a),\qquad Uc=S_0,\qquad Ud=0.
\]
The dimensions are
\[
 \ddim C^-_{a,b}=(2r+1,r),\qquad
 \ddim C^+_{a,b}=(2r+1,r+2).
\]
Their cores are indecomposable strings and $\ker U\subseteq\im V$,
so the same argument proves that they are indecomposable as
ordinary $A$-modules.

\begin{proposition}\label{prop:AR}
For $p\geq1$ and $a,b\geq0$ one has
\begin{equation}\label{eq:tau}
 \tau N_p=C^-_{p-1,0},\qquad
 \tau C^-_{a,b}=C^+_{a,b+1},\qquad
 \tau C^+_{a,b}=C^-_{a,b+1}.
\end{equation}
Moreover, the almost-split sequence ending at $N_p$ has an
indecomposable middle term.
\end{proposition}

We prove the assertion by minimal projective presentations.

\subsection{Projectives, injectives, and path maps}

The projective bases are
\[
 P_E:\ E=(1,w,x,z),\ F=(v,q),\qquad
 P_F:\ E=(u,h),\ F=(1,vu).
\]
Use $I_E=D_k(e_EA)$ coordinates $(A,B,C,D;L,M)$ dual respectively
to $(1,w,x,z;u,h)$. Its arrows act by
\[
 U(L,M)=(L,M,0,0),\quad V(A,B,C,D)=(C,D),\quad
 W(A,B,C,D)=(B,0,0,0).
\]
On $I_F=D_k(e_FA)$ use $(\alpha,\beta;\gamma,\delta)$ dual to
$(v,q;1,vu)$. Then
\[
 U(\gamma,\delta)=(\delta,0),\quad
 V(\alpha,\beta)=(\alpha,\beta),\quad
 W(\alpha,\beta)=(\beta,0).
\]
Dualizing multiplication gives the following Nakayama images of
the path maps between projectives. Here the coordinate output uses
the source notation just specified.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Path & Source and target & $E$-output & $F$-output\\
\midrule
$w$ & $I_E\to I_E$ & $(B,0,D,0)$ & $(M,0)$\\
$x$ & $I_E\to I_E$ & $(C,0,0,0)$ & $0$\\
$z$ & $I_E\to I_E$ & $(D,0,0,0)$ & $0$\\
$u$ & $I_E\to I_F$ & $(C,0)$ & $(L,0)$\\
$h$ & $I_E\to I_F$ & $(D,0)$ & $(M,0)$\\
$v$ & $I_F\to I_E$ & $(\alpha,\beta,\beta,0)$ & $(\delta,0)$\\
$q$ & $I_F\to I_E$ & $(\beta,0,0,0)$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
For instance, multiplication by $v$ sends both $w$ and $x$ to
$q$, explaining the repeated $\beta$ in that row. For a minimal
projective presentation $P_1\to P_0\to X\to0$, ordinary
$\tau X$ is the kernel of $\nu P_1\to\nu P_0$.

\subsection{The presentation of \texorpdfstring{$N_p$}{Np} and its extension space}

In $N_p$ one has
\[
 \im U+\im W=\Span_k(e_0,\ldots,e_p,o),\qquad
 \im V=\Span_k(z_0,\ldots,z_{p-1},f).
\]
Thus the top is represented by $s_0,\ldots,s_{p-1}$ at $E$
and $z_*$ at $F$. Its projective cover $P_E^p\oplus P_F\to N_p$ sends the $E$
generators to $s_i$ and the $F$-generator to $z_*$. Its kernel has
minimal $E$-generators
\[
 g_0=u_*-w_0,\qquad
 g_i=x_{i-1}-w_i\quad(1\leq i<p),
\]
where subscripts specify summands of $P_0$. The nonzero further images are
\[
 wg_0=h_*,\quad wg_i=z_{i-1}\ (1\leq i<p),\qquad
 vg_0=(vu)_*-q_0,\quad vg_i=q_{i-1}-q_i\ (1\leq i<p).
\]
The $g_i$ have distinct $w_i$ coordinates. The $wg_i$ have the
distinct coordinates $h_*,z_0,\ldots,z_{p-2}$. At $F$, the
coefficient of $(vu)_*$ first determines that of $vg_0$, and
successive $q_i$ coordinates determine the others. These are
$2p$ independent $E$-vectors and $p$ independent $F$-vectors.
The kernel has dimension
$(4p+2,2p+2)-(2p+2,p+2)=(2p,p)$, so they span it.
Also $xg_i=0$. Thus the kernel is $K_0^p$,
where $K_0$ has $E$-basis $g,d$, $F$-basis $f$, and
$Wg=d$, $Vg=f$, $Uf=0$. Its top is $(p,0)$, so
$P_1=P_E^p$ is the minimal cover. The matrix rows are
\[
 E_i:\ -wG_i+xG_{i+1}\quad(G_p=0),\qquad
 F:\ uG_0.
\]
After applying $\nu$, the kernel equations are
\[
 D_i=M_i=0,\quad B_i=C_{i+1}\ (i<p-1),\quad
 B_{p-1}=0,\quad C_0=L_0=0.
\]
The free coordinates $A_0,\ldots,A_{p-1},C_1,\ldots,C_{p-1}$
at $E$ and $L_1,\ldots,L_{p-1}$ at $F$ satisfy
\[
 UL_i=A_i,\qquad VC_i=L_i,\qquad WC_i=A_{i-1}.
\]
They identify the kernel with $C^-_{p-1,0}$.

Put $T=\tau N_p$. A homomorphism $K_0^p\to T$ is determined by
the images $t_i$ of the $g_i$ in
$\ker x_T=\Span(A_0,\ldots,A_{p-1})$. Thus
$\Hom_A(K_0^p,T)=\Mat_p(k)$. For a map $P_0\to T$, let
$c_{ij}$ be the coefficient of $C_j$ in the image of the generator
of the $i$th $P_E$ summand, where $0\leq i<p$ and $1\leq j<p$.
Let $\ell_j$ be the coefficient of $L_j$ in the image of the
$P_F$ generator. The restriction of this map has columns
\begin{align*}
 t_0&=\sum_{j=1}^{p-1}\ell_jA_j-
        \sum_{j=1}^{p-1}c_{0j}A_{j-1},\\
 t_i&=\sum_{j=1}^{p-1}c_{i-1,j}A_j-
        \sum_{j=1}^{p-1}c_{ij}A_{j-1}\quad(1\leq i<p).
\end{align*}
There are $p(p-1)+(p-1)=p^2-1$ parameters. If their matrix
vanishes, the equations in columns $1,\ldots,p-1$ are
\[
 c_{i,1}=0\ (1\leq i<p),\quad
 c_{i,j}=c_{i-1,j-1}\ (i\geq1,\ j\geq2),\quad
 c_{i,p-1}=0\ (0\leq i<p-1).
\]
If $i\geq j$, propagation reaches the first boundary; if $i<j$,
propagation in the other direction reaches the last boundary.
Hence every $c_{ij}$ vanishes. Column zero then gives every
$\ell_j=0$. This proves independence, including the empty
parameter list when $p=1$. The trace is
\[
 -c_{0,1}+\sum_{i=1}^{p-2}(c_{i-1,i}-c_{i,i+1})
       +c_{p-2,p-1}=0\quad(p\geq2),
\]
and is zero also for $p=1$.
Consequently the image is exactly the trace-zero hyperplane and
\begin{equation}\label{eq:Ext}
 \Ext_A^1(N_p,\tau N_p)=k.
\end{equation}
The matrix unit with $g_0\mapsto A_0$ and $g_i\mapsto0$ for
$i>0$ has trace one in every characteristic. It gives the nonzero
extension whose underlying spaces are $T\oplus N_p$, with the
single extra arrow entry
\begin{equation}\label{eq:middle}
 U(z_*)=e_0+A_0;
\end{equation}
all other arrow matrices are direct sums. Call this middle module
$E_p$. Since an almost-split extension ending at $N_p$ exists and
is nonzero in \eqref{eq:Ext}, every nonzero class in that
one-dimensional space is almost split. Hence
\begin{equation}\label{eq:AS}
 0\longrightarrow C^-_{p-1,0}\longrightarrow E_p
 \longrightarrow N_p\longrightarrow0
\end{equation}
is the ordinary almost-split sequence. Its middle dimension is
$(4p+1,2p+1)$.

\subsection{Presentations and kernels for all \texorpdfstring{$C^{\pm}_{a,b}$}{C-modules}}

In the following matrices, $G_i,H_j$ denote source $P_E$ columns
and $Z$ a source $P_F$ column. Rows named $T_i,R_j$ are target
$P_E$ summands mapping to the corresponding top vectors. Missing
columns are zero. The source and target projectives are
\begin{center}\small
\begin{tabular}{lll}
\toprule
Module & $P_0$ & $P_1$\\
\midrule
$C^+_{a,b}$, $a>0$ & $P_E^r\oplus P_F$ & $P_E^{r+1}$\\
$C^+_{0,b}$ & $P_E^b\oplus P_F$ & $P_E^{b+1}$\\
$C^-_{a,b}$, $a>0$ & $P_E^r$ & $P_E^r\oplus P_F$\\
$C^-_{0,b}$ & $P_E^{b+1}$ & $P_E^{b+1}\oplus P_F$\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection*{Generation and minimality.}
The tops of $C^+_{a,b}$ have basis $T_i,R_j$ at $E$ and $c$ at $F$.
For $C^-_{a,b}$ with $a>0$, the top has basis $T_i,R_j$ at $E$.
For $C^-_{0,b}$, it has basis $S_0,R_1,\ldots,R_b$ at $E$.
These statements follow by quotienting the displayed spaces by
$\im U+\im W$ at $E$ and by $\im V$ at $F$. They prove that the
displayed maps $P_0\to C^\pm_{a,b}$ are projective covers.

In a target projective summand indexed by $T_i$ or $R_j$, append that
index to a path to specify its coordinate. Append $*$ for the target
$P_F$ summand when it occurs. Thus $w_{T_i}$ and $z_{R_j}$ are
vectors in different specified projective summands. The symbols
$G_i,H_j,Z$ in the following calculation denote the columns of the
presentation matrix, regarded as vectors in $P_0$.
The symbol $[P]$ is the indicator of the condition $P$; a term
with zero indicator is omitted, including its path coordinate.
The required path products are
\[
 wx=z,\quad vw=vx=q,\quad wu=h,
\]
and
\[
 w^2=wz=vz=vh=uq=uvu=wh=0.
\]
Every $E$-column below is killed by $x=uv$.

\paragraph{The case $C^+_{a,b}$ with $a>0$.}
The $E$-columns are
\begin{align*}
G_0&=u_*-w_{T_0},\\
G_i&=x_{T_{i-1}}-w_{T_i}\quad(1\leq i<a),\\
H_0&=-z_{T_{a-1}}+[b>0]x_{R_1},\\
H_j&=-w_{R_j}+[j<b]x_{R_{j+1}}\quad(1\leq j\leq b).
\end{align*}
They lie in the kernel because the corresponding images in
$C^+_{a,b}$ are respectively $S_0-S_0$, $S_i-S_i$,
$-yS_a+[b>0]Q_0$, and $-Q_j+Q_j$, with the final
zero image interpreted at $j=b$.
Their nonzero $w$-images are
\[
wG_0=h_*,\quad wG_i=z_{T_{i-1}}\ (1\leq i<a),\quad
wH_j=z_{R_{j+1}}\ (0\leq j<b).
\]
The $r+1$ columns together with these $r$ vectors are independent.
Indeed, the coordinates $w_{T_i}$ first determine the coefficients
of all $G_i$; the coordinates $w_{R_j}$ determine those of
$H_j$ for $j\geq1$; the coordinate $z_{T_{a-1}}$ determines
that of $H_0$. The remaining vectors have the distinct coordinates
$h_*,z_{T_0},\ldots,z_{T_{a-2}},z_{R_1},\ldots,z_{R_b}$.

At $F$ the images are
\begin{align*}
vG_0&=(vu)_*-q_{T_0},&
vG_i&=q_{T_{i-1}}-q_{T_i},\\
vH_0&=[b>0]q_{R_1},&
vH_j&=-q_{R_j}+[j<b]q_{R_{j+1}}.
\end{align*}
The only relation among the $vH_j$ is
$\sum_{j=0}^b vH_j=0$. The list
\[
vG_0,\ldots,vG_{a-1},vH_0,\ldots,vH_{b-1}
\]
is independent: its coordinate minors on
$(vu)_*,q_{T_1},\ldots,q_{T_{a-1}}$ and
$q_{R_1},\ldots,q_{R_b}$ are triangular with diagonal entries
$1$ or $-1$. Thus the generated submodule has dimension $(2r+1,r)$,
the dimension of the kernel. Its radical consists exactly of the
listed $w$- and $v$-images. Its top therefore has dimension $(r+1,0)$.

\paragraph{The case $C^+_{0,b}$.}
Here
\[
H_0=-h_*+[b>0]x_{R_1},\qquad
H_j=-w_{R_j}+[j<b]x_{R_{j+1}}\quad(1\leq j\leq b).
\]
Their images in $C^+_{0,b}$ vanish because the image of $h_*$ is $yS_0$.
The $w$-images are $wH_j=z_{R_{j+1}}$ for $0\leq j<b$.
The $E$-columns have respective pivot coordinates $h_*$ and
$w_{R_1},\ldots,w_{R_b}$, whereas their nonzero $w$-images
have distinct coordinates $z_{R_1},\ldots,z_{R_b}$.
The $v$-images satisfy the same telescoping relation as the $H$-columns
in the preceding case, and $vH_0,\ldots,vH_{b-1}$ are independent.
The resulting dimension and top dimension are $(2b+1,b)$ and
$(b+1,0)$, respectively. When $b=0$, the sole column is $-h_*$;
both its $w$- and $v$-images vanish, so the same statements hold.

\paragraph{The case $C^-_{a,b}$ with $a>0$.}
The columns are
\begin{align*}
G_i&=x_{T_{i-1}}-w_{T_i}\quad(1\leq i<a),\\
H_0&=-z_{T_{a-1}}+[b>0]x_{R_1},\\
H_j&=-w_{R_j}+[j<b]x_{R_{j+1}}\quad(1\leq j\leq b),
&Z&=q_{T_0}.
\end{align*}
They all lie in the kernel; the additional $F$-column has image
$qT_0=VyT_0=VS_0=0$. Also $uZ=0$.
An $E$-basis for their generated submodule consists of the $r$
$E$-columns together with
\[
z_{T_0},\ldots,z_{T_{a-2}},z_{R_1},\ldots,z_{R_b}.
\]
The same ordered coordinate argument as above proves independence.
An $F$-basis is
\[
Z,vG_1,\ldots,vG_{a-1},vH_0,\ldots,vH_{b-1}.
\]
On the $T$-coordinates this is the list
$q_{T_0},q_{T_0}-q_{T_1},\ldots,q_{T_{a-2}}-q_{T_{a-1}}$;
on the $R$-coordinates it is the independent telescoping list above.
The dimensions are consequently $(2r-1,r)$. The radical is generated
by the $w$- and $v$-images of the $E$-columns, and the class of $Z$
is an additional $F$-top vector. The top dimension is $(r,1)$.
For $a=1,b=0$, the two columns are exactly $-z_{T_0}$ and $q_{T_0}$;
both are killed by all arrows.

\paragraph{The case $C^-_{0,b}$.}
The target rows are indexed by $R_0,R_1,\ldots,R_b$, with the
generator in row $R_0$ mapping to $S_0$. The columns are
\[
H_i=-w_{R_{i-1}}+[i\leq b]x_{R_i}\quad(1\leq i\leq b+1),
\qquad Z=v_{R_0}.
\]
The identities $yS_0=Q_0$ for $b>0$, $yS_0=0$ for $b=0$,
and $xR_i=Q_{i-1}$ show that these columns lie in the kernel.
Their further images are
\begin{align*}
wH_i&=[i\leq b]z_{R_i},&
vH_i&=-q_{R_{i-1}}+[i\leq b]q_{R_i},\\
uZ&=x_{R_0},&wuZ&=z_{R_0},&vuZ&=q_{R_0}
     =-\sum_{i=1}^{b+1}vH_i.
\end{align*}
An $E$-basis is
\[
H_1,\ldots,H_{b+1},x_{R_0},z_{R_0},\ldots,z_{R_b}.
\]
The $H_i$ have distinct $w$-coordinates, so this list is independent.
An $F$-basis is $Z,vH_1,\ldots,vH_{b+1}$: the first vector has a
$v$-coordinate, and the remaining vectors form a triangular basis of
the $q$-coordinates, with diagonal entries $-1$.
Thus the dimension is $(2b+3,b+2)$. Its radical has $E$-basis
$x_{R_0},z_{R_0},\ldots,z_{R_b}$ and $F$-basis
$q_{R_0},\ldots,q_{R_b}$, giving top dimension $(b+1,1)$.
For $b=0$, these lists reduce to the basis
$(w,x,z;v,q)$ of $\rad P_E$.

In every case the independent lists have the dimension of
$\ker(P_0\to C^\pm_{a,b})$, obtained by subtracting the module's
dimension vector from that of $P_0$. They therefore span the kernel.
The columns represent a basis of its top, so the displayed $P_1$
is its projective cover. All coordinate minors used above have
determinant $1$ or $-1$.

\subsubsection*{Case $C^+_{a,b}$, $a>0$.}
Here $P_0=P_E^r\oplus P_F$, $P_1=P_E^{r+1}$, with columns
$G_0,\ldots,G_{a-1},H_0,\ldots,H_b$. The rows are
\begin{align*}
 T_i &: xG_{i+1}-wG_i-[i=a-1]zH_0,\\
 R_j &: xH_{j-1}-wH_j\quad(1\leq j\leq b),\\
 F &: uG_0,
\end{align*}
where $G_a=0$ and $[P]$ is $1$ or $0$ according as $P$ holds
or fails. If $b=0$, the $H_0$ column is still the nonzero vector
$-z$ in the final $T$ row and must be retained.

Use uppercase injective coordinates on the $G_i$ and lowercase
$(a_j,b_j,c_j,d_j;\ell_j,m_j)$ on the $H_j$. The kernel equations are
\begin{gather*}
 D_i=M_i=0,\quad C_0=L_0=0,\quad
 B_i=C_{i+1}\ (i<a-1),\quad B_{a-1}=-d_0,\\
 d_j=m_j=0\ (j\geq1),\qquad b_j=c_{j-1}\ (j\geq1).
\end{gather*}
Thus $b_0,d_0,m_0$ and all $a_j,c_j,\ell_j$ are free, together
with the indicated uppercase free coordinates. The following
basis identifies the kernel with $C^-_{a,b+1}$:
\begin{gather*}
 S_i=A_i\ (i<a),\quad S_a=-b_0,\qquad
 T_i=C_{i+1}\ (i<a-1),\quad T_{a-1}=-d_0,\\
 R_j=-c_{j-1},\quad Q_{j-1}=-a_{j-1}\quad(1\leq j\leq b+1).
\end{gather*}
The matching $F$-vectors are $L_{i+1}$, $-m_0$ and
$-\ell_{j-1}$, in the same order. Each coordinate vector means
the solution with that free coordinate one and the other free
coordinates zero; dependent coordinates are included.

\subsubsection*{Case $C^+_{0,b}$.}
Now $P_0=P_E^b\oplus P_F$, $P_1=P_E^{b+1}$, with columns
$H_0,\ldots,H_b$ and rows
\[
 R_j:xH_{j-1}-wH_j\quad(1\leq j\leq b),\qquad
 F:-hH_0.
\]
For $b=0$ this is the path map $-wu:P_E\to P_F$.
The kernel equations are $d_j=m_j=0$ for all $j$ and
$b_j=c_{j-1}$ for $j\geq1$. Set
\[
 S_0=b_0,\qquad R_j=c_{j-1},\qquad Q_{j-1}=a_{j-1},
\]
using $\ell_{j-1}$ at $F$. This is $C^-_{0,b+1}$.

\subsubsection*{Case $C^-_{a,b}$, $a>0$.}
Here $P_0=P_E^r$, $P_1=P_E^r\oplus P_F$, with columns
$G_1,\ldots,G_{a-1},H_0,\ldots,H_b,Z$ and $G_0=G_a=0$.
The rows are
\begin{align*}
 T_i &:xG_{i+1}-wG_i-[i=a-1]zH_0+[i=0]qZ,\\
 R_j &:xH_{j-1}-wH_j\quad(1\leq j\leq b).
\end{align*}
The case $a=1,b=0$ has exactly the two columns $-z,q$.
Use the preceding injective coordinates and
$(\alpha,\beta;\gamma,\delta)$ on $Z$. All $D_i,M_i$ and
all $d_j,m_j$ for $j\geq1$ vanish, while
$b_j=c_{j-1}$ for $1\leq j\leq b$,
$B_i=C_{i+1}$ for $1\leq i<a-1$, and
$B_{a-1}=-d_0$ when $a>1$. The additional boundary equation is
\[
 \beta=-C_1\quad(a>1),\qquad \beta=d_0\quad(a=1).
\]
An explicit basis for the kernel is
\begin{align*}
 S_0&=\alpha,\qquad
 S_i=\alpha-\sum_{k=1}^{i}A_k\quad(1\leq i<a),\\
 S_a&=\alpha-\sum_{k=1}^{a-1}A_k+b_0,\\
 T_i&=-\sum_{k=1}^{i+1}C_k\quad(0\leq i<a-1),\qquad
 T_{a-1}=d_0-\sum_{k=1}^{a-1}C_k,\\
 R_j&=c_{j-1},\qquad Q_{j-1}=a_{j-1}\quad(1\leq j\leq b+1).
\end{align*}
At $F$ use
\[
 \delta-\sum_{k=1}^{i+1}L_k\ (i<a-1),\quad
 \delta-\sum_{k=1}^{a-1}L_k+m_0,\quad
 \ell_{j-1},\quad d=\gamma,\ c=\delta.
\]
These give $C^+_{a,b+1}$. To check the boundary signs when
$a>1$, the free $C_1$ vector has
$WC_1=-\alpha$, $VC_1=L_1-\delta$, and
$xC_1=A_1-\alpha$. The successive sums therefore satisfy
$WT_i=S_i$ and $xT_i=S_{i+1}$ exactly. For $a=1$, the sums
are empty and the relation $\beta=d_0$ supplies those same
boundary terms. All basis changes are invertible over every field.

\subsubsection*{Case $C^-_{0,b}$.}
Here $P_0=P_E^{b+1}$, with rows $R_0,\ldots,R_b$, and
$P_1=P_E^{b+1}\oplus P_F$, with columns
$H_1,\ldots,H_{b+1},Z$. Put $H_0=0$ and use
\[
 R_j:xH_j-wH_{j+1}+[j=0]vZ\quad(0\leq j\leq b).
\]
The $Z$ column maps by $v$ into $R_0$, so its $u$- and
$wu$-images provide the two additional $E$-kernel vectors
counted above. The Nakayama kernel equations are
\begin{gather*}
 D_j=0\ (1\leq j\leq b+1),\quad\beta=0,\quad B_1=\alpha,\\
 B_{j+1}=C_j\ (1\leq j\leq b),\quad
 M_1=\delta,\quad M_j=0\ (2\leq j\leq b+1).
\end{gather*}
The free $E$-coordinates are $A_j,C_j$ for $1\leq j\leq b+1$
and $\alpha$; the free $F$-coordinates are $L_j,\gamma,\delta$.
Set $S_0=\alpha$, $R_j=C_j$, $Q_{j-1}=A_j$, with
$H_j=L_j$ and extra $d=\gamma,c=\delta$. Including the dependent
coordinates $B_1=\alpha$ and $M_1=\delta$ gives
$WS_0=Q_0$ and $Uc=S_0$. This is $C^+_{0,b+1}$, also when
$b=0$.

These four computations establish all of \eqref{eq:tau}.

\subsection{The full endomorphism ring of the middle term}

Let $T=C^-_{p-1,0}$. Its $R$-basis is
\[
 A_0,\ldots,A_{p-1},C_1,\ldots,C_{p-1},\qquad
 xC_j=A_j,\quad yC_j=A_{j-1}.
\]
The $R$-module underlying the $E$-space of $E_p$ is
$T_R\oplus(N_p)_R$. Its defects are
\[
 \Adef(T)=\Bdef(T)=k[A_0],\quad
 \Adef(N_p)=k[e_0],\quad
 \Bdef(N_p)=k[e_0]\oplus k[o].
\]
The two flags of \eqref{eq:flags} are
\begin{equation}\label{eq:middleflags}
 L=k[A_0],\qquad J=k([A_0]+[e_0]).
\end{equation}
Indeed, $V(A_0)=0$, $V(e_0)=f$, and the extra image of $U$
modulo $x(T_R\oplus(N_p)_R)$ is $A_0+e_0$.
Also $\ker U=kf$.

Put $Z_N=\Span_k(e_0,\ldots,e_{p-1},o)$, the common kernel
of $x$ and $y$ on $N_p$. The following four formulas describe
all $R$-homomorphisms between the two summands. An endomorphism
of $T_R$ has the form
\begin{equation}\label{eq:EndT}
 A_j\longmapsto\alpha A_j,\qquad
 C_j\longmapsto\alpha C_j+r_j,
 \quad r_j\in\Span_k(A_0,\ldots,A_{p-1}).
\end{equation}
An endomorphism $b$ of $(N_p)_R$ has the form
\begin{align}\label{eq:EndN}
 b(e_0)&=\beta e_0+c_N o,&
 b(e_i)&=\beta e_i\quad(1\leq i\leq p),&
 b(o)&=\beta o,\notag\\
 b(s_i)&=\beta s_i+c_N[i=0]e_p+r_i,
 &&r_i\in Z_N.
\end{align}
A map $f:T_R\to(N_p)_R$ has the form
\begin{align}\label{eq:crossTN}
 f(A_0)&=a e_0+c_f o,& f(A_j)&=a e_j\quad(1\leq j<p),\notag\\
 f(C_j)&=a s_{j-1}+c_f[j=1]e_p+r'_j,
 &&r'_j\in Z_N.
\end{align}
A map $g:(N_p)_R\to T_R$ kills every $e_i$ and $o$ and
sends each $s_i$ arbitrarily into $\Span_k(A_0,\ldots,A_{p-1})$.

We verify the coefficients. In \eqref{eq:EndT},
let $m_{ij}$ be the coefficient of $C_i$ in the image of $C_j$.
The equalities $xC_j=yC_{j+1}$, for $1\leq j<p-1$, give
\[
 m_{1,j+1}=0,\qquad m_{p-1,j}=0,\qquad
 m_{i,j}=m_{i+1,j+1}\quad(1\leq i<p-1).
\]
The first and last boundaries kill every off-diagonal entry; the
diagonal entries are equal. The equations at $A_0=yC_1$ and
$A_{p-1}=xC_{p-1}$ then give \eqref{eq:EndT}. When $p=1$,
$T_R=kA_0$, so the same conclusion holds.

For \eqref{eq:EndN}, write
$b(s_i)=\sum_{r=0}^{p-1}m_{ri}s_r+d_i e_p+r_i$ with $r_i\in Z_N$.
The identities $e_i=xs_{i-1}=ys_i$, $1\leq i<p$, imply
\[
 m_{0i}=0,\quad m_{p-1,i-1}=0,\quad
 m_{r,i}=m_{r-1,i-1}\ (1\leq r<p),\quad d_i=0.
\]
These boundary equations make $(m_{ri})$ scalar. The remaining
equations $e_0=ys_0$, $e_p=xs_{p-1}$ and $o=ye_p$ give
\eqref{eq:EndN}, with $c_N=d_0$. They also handle $p=1$.

For \eqref{eq:crossTN}, let $m_{rj}$ be the coefficient of $s_r$
in $f(C_j)$. The equations $yf(A_j)=0$ give $m_{p-1,j}=0$.
Comparing $xf(C_{j-1})=yf(C_j)$ gives
\[
 m_{0j}=0,\qquad m_{rj}=m_{r-1,j-1}\quad(j\geq2).
\]
Propagation to the zero final row kills $m_{r1}$ for $r\geq1$.
The remaining diagonal is $a$, and the possible $e_p$ coefficient
occurs only in $f(C_1)$, giving the displayed $c_f$ terms.
For the reverse map let $n_{ji}$ be the coefficient of $C_j$ in
$g(s_i)$. The equations $xg(s_{i-1})=yg(s_i)$ imply
\[
 n_{1i}=0,\qquad n_{j+1,i}=n_{j,i-1},\qquad n_{p-1,i-1}=0.
\]
The two boundaries force all $n_{ji}$ to vanish. The equations on
$e_i,o$ then give the stated reverse map. For $p=1$ both cross-map
formulas follow directly from the common kernels. Substitution verifies
that every map in these four lists commutes with $x,y$.

Write an $A$-endomorphism of $E_p$ in these four blocks on its
$E$-space. Preservation of $L$ in \eqref{eq:middleflags} forces
$a=0$. Preservation of $J$ then gives
\begin{equation}\label{eq:scalarflags}
 \alpha=\beta=\lambda,\qquad c_f+c_N=0.
\end{equation}
The scalar $\lambda$ is the action on the invariant line $ko$.
It therefore defines a surjective algebra homomorphism
\[
 \End_A(E_p)\longrightarrow k.
\]
Let $\mathfrak n$ be its kernel. Every element of $\mathfrak n$
preserves the following common filtration of the $E$-space and
maps each term into the next:
\[
 (E_p)_E\ \supseteq\
 W_1:=\Span_k(A_0,\ldots,A_{p-1},e_0,\ldots,e_p,o)
 \ \supseteq\ ko\ \supseteq\ 0.
\]
Indeed, \eqref{eq:EndT}--\eqref{eq:crossTN} with $\lambda=a=0$
give
\[
 A_0\mapsto c_f o,\quad e_0\mapsto c_N o,
 \quad A_j,e_i,o\mapsto0\quad(j,i\geq1).
\]
Thus every product of three elements of $\mathfrak n$ vanishes
on the $E$-space.

For its $F$-space, the image of $U$ is spanned by
\[
 A_1,\ldots,A_{p-1},\ e_1,\ldots,e_p,\ A_0+e_0.
\]
Equation~\eqref{eq:scalarflags} shows that an element $h\in\mathfrak n$
kills this image. Hence $Uh_F=h_EU=0$, and
$\im h_F\subseteq\ker U=kf$. Moreover,
\[
 h_F(f)=h_F(Ve_0)=Vh_E(e_0)=c_N V(o)=0.
\]
Every product of two elements of $\mathfrak n$ therefore vanishes
on the $F$-space. We conclude that
\[
 \mathfrak n^3=0,\qquad \End_A(E_p)/\mathfrak n\simeq k.
\]
An endomorphism with nonzero image in this quotient is invertible,
by a finite geometric series in $\mathfrak n$. Thus $\mathfrak n$
is the Jacobson radical, the endomorphism ring is local, and $E_p$
is indecomposable. This completes Proposition~\ref{prop:AR}.

\subsection{Distinct orbits and positive linear growth}

Induction in \eqref{eq:tau} yields, for $j\geq1$,
\[
 \tau^jN_p\simeq
 \begin{cases}
 C^-_{p-1,j-1},&j\text{ odd},\\
 C^+_{p-1,j-1},&j\text{ even}.
 \end{cases}
\]
Thus every positive iterate exists and
\begin{equation}\label{eq:growth}
 \dim_E\tau^jN_p=2p+2j-3,\qquad
 \dim_F\tau^jN_p=
 \begin{cases}p+j-2,&j\text{ odd},\\p+j,&j\text{ even}.
 \end{cases}
\end{equation}
Every positive translate has odd $E$-dimension, whereas each
$N_q$ has even $E$-dimension. Since the $N_p$ themselves have
different dimensions, their maximal $\tau$-orbits are pairwise
distinct. Their total dimensions are
\[
 \dim\tau^jN_p=
 \begin{cases}3p+3j-5,&j\text{ odd},\\3p+3j-3,&j\text{ even},
 \end{cases}
\]
so the growth coefficient is three. By \eqref{eq:AS}, each $N_p$
has precisely one indecomposable irreducible predecessor in the
ordinary Auslander--Reiten quiver.

\section{Infinitely many components}\label{sec:boundary}

We begin with an elementary bound for leaves of a graph.

\begin{lemma}\label{lem:four-leaves}
Let $H$ be a connected simple graph and let $h:V(H)\to\mathbb R_{>0}$
satisfy
\[
  \sum_{w\sim v}h(w)\leq 2h(v)
  \qquad(v\in V(H)).
\]
Then $H$ has at most four vertices of degree one.
\end{lemma}

\begin{proof}
We first record a consequence of the inequality. Suppose a finite
connected subgraph $K$ admits positive weights $c(v)$ satisfying
\[
  \sum_{w\sim_K v}c(w)=2c(v)\qquad(v\in V(K)).
\]
Multiplying the inequalities for $h$ by $c(v)$ and summing over $K$
gives
\[
\begin{split}
0&=\sum_{v\in V(K)}c(v)
 \left(2h(v)-\sum_{w\sim_K v}h(w)\right)\\
 &\geq\sum_{v\in V(K)}c(v)
 \sum_{\substack{w\sim_H v\\\{v,w\}\notin E(K)}}h(w)\geq0.
\end{split}
\]
The first equality follows by interchanging the two finite sums.
Positivity implies that no edge of $H$ incident with $K$ is omitted
from $K$. Connectivity then gives $H=K$.

If $H$ contains a cycle, give every vertex of that cycle weight one.
The preceding observation shows that $H$ is precisely that cycle,
which has no leaves. We may therefore assume that $H$ is a tree.
If a vertex has at least four neighbors, take the four-edge star at
that vertex. Weights two at its center and one at its four leaves
satisfy the displayed equality. Thus $H$ is that star and has four
leaves.

It remains to consider a tree of maximum degree three. If it has two
vertices of degree three, choose such a pair whose distance is least.
The internal vertices of their joining path have degree two. Add the
two other neighbors at each endpoint to this path. The resulting
finite subtree has four leaves. Assign weight two to every vertex
on the joining path and weight one to its four leaves. These weights
again satisfy the equality, so $H$ is this subtree. If there is at
most one vertex of degree three, deleting it, when present, leaves
at most three paths. Each such path contributes at most one leaf
of $H$. With no vertex of degree three, $H$ is a path and has at
most two leaves. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:boundary}
Let $\Lambda$ be a finite-dimensional algebra over an algebraically
closed field. Suppose that infinitely many indecomposable modules
$X_i$ satisfy the following conditions:
\begin{enumerate}
\item Every positive power of $\tau$ is defined at $X_i$.
\item The maximal $\tau$-orbits of the $X_i$ are pairwise distinct.
\item The almost-split sequence ending at $X_i$ has an indecomposable
middle term.
\item For some $a_i>0$, one has $\dim\tau^nX_i/n\to a_i$.
\end{enumerate}
Then infinitely many full ordinary Auslander--Reiten components
contain the $X_i$, and none of these components is a homogeneous
stable tube.
\end{lemma}

\begin{proof}
Fix a full ordinary component $\mathcal C$. Collapse each maximal
$\tau$-orbit to one vertex, discard loops, and forget arrow
directions and multiplicities. This gives a connected simple graph
$G$. Let $S$ be the set of its orbit vertices containing a projective
or an injective. There are only finitely many such orbits, since
there are finitely many indecomposable projectives and injectives.
Every orbit outside $S$ is fully stable: failure of a positive or
negative iterate would give a projective or injective endpoint.

First, $G$ is locally finite. Fix a representative $X$ of an orbit
$O$. For any neighboring orbit $O'\notin S$, choose an arrow
witnessing adjacency and translate it to $X$ along the finite
available segment of $O$. This is legitimate in both directions:
if both endpoints of an arrow are nonprojective, applying the mesh
rule twice gives the arrow between their $\tau$-translates; the
inverse statement holds for noninjective endpoints. The required
segment exists in $O$, while every iterate exists in $O'$.
Thus each such $O'$ has a representative incident with $X$.
Local finiteness of the ordinary quiver gives finitely many such
orbits, and the remaining neighbors belong to the finite set $S$.

Removing a finite set from a connected locally finite graph leaves
only finitely many connected components: if the removed set is
nonempty, every remaining component meets its finite neighbor set.
Write the components of $G\setminus S$ as $H_1,\ldots,H_t$.
Only finitely many distinguished $X_i$-orbits lie in $S$.

Consider an $H=H_j$ which contains a distinguished orbit. All of
its orbits are fully stable. If $X\to Y$ is an arrow between
representatives in $H$, the two adjacent meshes give
\begin{align*}
 \dim\tau^nX&\leq\dim\tau^nY+\dim\tau^{n+1}Y,\\
 \dim\tau^{n+1}Y&\leq\dim\tau^nX+\dim\tau^{n+1}X.
\end{align*}
Consequently an $O(n)$ upper bound on positive translation growth
passes across each edge, in both directions and with any fixed
choice of representative. Starting from the distinguished orbit,
every representative $X_O$ for $O\in H$ satisfies
$\dim\tau^nX_O=O_O(n)$.

The graph $H$ is countable. For each orbit define
\[
 h_N(O)=\frac1{N^2}\sum_{n=N}^{2N}\dim\tau^nX_O.
\]
These sequences are bounded and nonnegative. A diagonal subsequence
$N_j\to\infty$ makes them converge simultaneously for every
vertex; write the limit as $h(O)$. Changing $X_O$ by a fixed
$\tau$-shift alters $h_N(O)$ by $O_O(1/N)$, since only finitely
many terms of size $O(N)$ enter or leave the sum. Thus $h$ is
independent of the representatives. At the distinguished orbit,
the limit is $3a_i/2>0$.

For a vertex $O$ and any finite set of its distinct neighbors
$O_1,\ldots,O_r$ in $H$, choose arrows witnessing their
adjacencies. Replace an outgoing arrow by its incoming mesh partner,
and translate along the fully stable orbits so that the chosen
modules are predecessors of $X_O$. They are distinct because their
orbits are distinct. The length equation for that almost-split
sequence gives fixed integers $s_1,\ldots,s_r$ such that
\[
 \sum_{j=1}^r\dim\tau^{n+s_j}X_{O_j}
 \leq\dim\tau^nX_O+\dim\tau^{n+1}X_O.
\]
Other summands, repeated copies, and loops have simply been omitted
from the nonnegative sum. Averaging yields
\begin{equation}\label{eq:superharmonic}
 \sum_{O'\sim O}h(O')\leq2h(O).
\end{equation}
If $h$ vanished at a vertex, this inequality would force it to
vanish at every neighbor. Connectivity and its positive value at
the distinguished orbit therefore imply $h>0$ on $H$.

Lemma~\ref{lem:four-leaves}, applied to \eqref{eq:superharmonic},
shows that $H$ has at most four leaves.

Finally, any retained distinguished orbit has degree at most one
in $H$. Indeed, each of its $H$-neighbors is fully stable, so its
adjacency can be translated and converted to an incoming arrow at
the chosen $X_i$. Distinct neighboring orbits yield distinct
indecomposable predecessors. The middle term ending at $X_i$ is
indecomposable, so there is at most one such predecessor. If $H$
has more than one vertex, the distinguished orbit is therefore a
leaf. If $H$ is a singleton, it contains only that one orbit.
Hence each $H$ contains at most four distinguished orbits, and a
fixed full component $\mathcal C$ contains only finitely many of
them. Infinitely many distinct distinguished orbits must consequently
meet infinitely many full components. Positive linear growth rules
out periodicity, whereas every vertex of a homogeneous stable tube
is $\tau$-periodic. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The basis \eqref{eq:basis} gives $\dim_k A=10$.
The rank-three bimodule following \eqref{eq:mu} proves
one-domesticity, and
\eqref{eq:CB} gives the unique generic of endolength three.
Proposition~\ref{prop:AR} gives the indecomposable modules $N_p$,
$p\geq1$, with indecomposable almost-split middle terms.
Equation~\eqref{eq:growth} places them in pairwise distinct
maximal $\tau$-orbits and gives $\dim_k\tau^nN_p=3n+O_p(1)$.
Lemma~\ref{lem:boundary} therefore places them in infinitely many
components, each of which is nonhomogeneous.
\end{proof}

\end{document}